\documentclass[11pt,letterpaper,twoside,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs,graphicx}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{pdftitle={Character coefficients for integrals of odd products of hyperbolic tangents},
pdfauthor={Will Howe, Grant Huffman, Jensen Kohlmeyer, Liam Kruer},
pdfsubject={Mathematical research note},pdfkeywords={Mellin transform, Dirichlet character, hyperbolic tangent integral}}
\newtheorem{theorem}{Theorem}[section]

\newcommand{\src}[2]{\href{#1}{#2}}
\newcommand{\Z}{\mathbb Z}

\newcommand{\dd}{\mathop{}\!\mathrm d}

\title[Odd products of hyperbolic tangents]{Character coefficients for integrals of odd products of hyperbolic tangents}
\author[W. Howe]{Will Howe}
\author[G. Huffman]{Grant Huffman}
\author[J. Kohlmeyer]{Jensen Kohlmeyer}
\author[L. Kruer]{Liam Kruer}
\date{November 19, 2026}
\thanks{The authors acknowledge assistance from OpenAI Codex in mathematical exploration, checking, and manuscript preparation. OpenAI Codex drafted the proof and ran the accompanying checks.}
\begin{document}
\begin{abstract}
For odd \(n\ge3\), we express the integral of \(x^{-2}\prod_{k=1}^{n}\tanh(kx)\) on the positive half-line in terms of derivatives of primitive even Dirichlet \(L\)-functions at \(-1\) and logarithms of integers. Finite character sums determine all coefficients, including the rational coefficient of each logarithm.
\end{abstract}
\maketitle
\section{Reduction to primitive characters}
Michael Smith asked for the coefficients in a reduction of
\(I_n=\int_0^\infty x^{-2}\prod_{k=1}^n\tanh(kx)\dd x\) for odd \(n\ge3\).
The following finite formula gives every primitive-character and logarithmic
coefficient. Smith supplied the Mellin representation, parity observation, and
low-order evaluations \cite{smith}.
\begin{theorem}For every odd \(n\ge3\), formula~\eqref{eq:odd} expresses \(I_n\)
as a sum of primitive even Dirichlet \(L\)-derivatives at \(-1\) and logarithms
of positive integers. Its logarithmic coefficients are rational. The following
finite character sums specify every coefficient.\end{theorem}

\begin{proof}Let \(L=2\operatorname{lcm}(1,\ldots,n)\) and
\(P(z)=\prod_{k=1}^n(1-z^k)/(1+z^k)=1+\sum_{m\ge1}c(m)z^m\).
At a primitive \(2j\)-th root the excess of denominator zeros over numerator
zeros is either zero or one, by counting odd and even multiples of \(j\).
Odd-order roots give no poles. Thus \(F(z)=(1-z^L)P(z)\) is a polynomial of
degree at most \(L\), and \(c(m)\) is \(L\)-periodic for \(m\ge1\).
For odd \(n\), \(z^LF(1/z)=F(z)\), so \(c(-m)=c(m)\) on residue classes.

For \(q\mid L\), let \(d=L/q\). For each character \(\chi\bmod q\), set
\[
 b_{q,\chi}=\frac{1}{\varphi(q)}
 \sum_{u\in(\Z/q\Z)^\times} c(du)\overline{\chi(u)} .
\]
Use \(u=1\) for \(q=1\). Only even characters survive. Splitting \(m\) by
\(\gcd(m,L)\) and using character orthogonality gives, for \(\Re s>1\),
\[
 D(s)=\sum_{m\ge1}c(m)m^{-s}=\sum_{q\mid L}\sum_{\chi\bmod q}
 b_{q,\chi}(L/q)^{-s}L(s,\chi)=\sum_{\psi}H_\psi(s)L(s,\psi).
\]
The final sum runs over primitive even characters, including the trivial
conductor-one character. Compute \(H_\psi(s)=\sum_t h_{\psi,t}t^{-s}\) by
adding, for each \(\chi\bmod q\) induced by \(\psi\) of conductor \(f\), the polynomial
\[
 b_{q,\chi}(L/q)^{-s}
 \prod_{\substack{p\mid q\\p\nmid f}}\bigl(1-\psi(p)p^{-s}\bigr).
\]

\newpage
This also gives a test for which primitive derivative coefficients vanish. The result is
\begin{equation}\label{eq:odd}
 \boxed{\displaystyle I_n=-2\sum_\psi H_\psi(-1)L'(-1,\psi)
    +2\sum_t t\log(t)\sum_\psi h_{\psi,t}L(-1,\psi).}
\end{equation}
The coefficient of each \(\log t\) is rational. All factors lie in a common
cyclotomic field, and its Galois group permutes the terms indexed by \(\psi\),
as follows for \(L(-1,\psi)\) from
\(-\tfrac f2\sum_{a=1}^f\psi(a)B_2(a/f)\) with \(B_2(x)=x^2-x+1/6\).
Derivative coefficients can be algebraic and combine in conjugate pairs.

To justify evaluation at \(-1\), put \(G(x)=P(e^{-2x})\). For \(\Re s>1\),
the Mellin transform of \(G-1\) is \(2^{-s}\Gamma(s)D(s)\). Its continuation
to \(\Re s>-n\) is
\(\int_0^1 x^{s-1}G(x)\dd x+\int_1^\infty x^{s-1}(G(x)-1)\dd x-1/s\).
At \(s=-1\) this equals \(I_n\). The residue of \(\Gamma\) there is \(-1\),
so \(D(-1)=0\) and \(I_n=-2D'(-1)\), giving the formula.
At \(n=3\), \(D(s)/\zeta(s)=-2+2\,2^{-s}+2\,3^{-s}+4\,4^{-s}-4\,6^{-s}\).
This recovers \(I_3=\log(27/4)\). \end{proof}


\begin{thebibliography}{9}\small
\bibitem{smith} M. Smith, \emph{Closed form of an integral of products of hyperbolic tangents},
Mathematics Stack Exchange, \src{https://math.stackexchange.com/questions/5150767}{question 5150767}.
\end{thebibliography}
\end{document}